\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[title]{appendix}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{pdftitle={Equivalence of erasing pattern languages is undecidable over a binary alphabet},
  pdfauthor={Peter Graham},colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{cited}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Lang}{\mathcal L}
\newcommand{\eps}{\varepsilon}
\newcommand{\st}{{\ast}}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\neq}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\newcommand{\Expr}{\mathcal E}
\title{Equivalence of erasing pattern languages is undecidable over a binary alphabet}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 23, 2026}

\begin{document}
\maketitle
\begin{abstract}
A pattern is a word made of letters and variables, and its erasing pattern
language is the set of words obtained by replacing each variable, in the same
way at all its occurrences, by a possibly empty word. We prove that no
algorithm decides whether two patterns over the alphabet $\{0,1\}$ have the
same erasing pattern language. This disproves a conjecture of Tao Jiang, Arto
Salomaa, Kai Salomaa and Sheng Yu, who proved that inclusion of erasing pattern
languages is undecidable and conjectured that equality is decidable. Dirk
Nowotka and Max Wiedenh\"oft had proved undecidability when the variables may
in addition carry regular or length constraints. The use of tests for errors in an
encoded computation comes from the inclusion proof of the four authors and its
refinement by Dominik Freydenberger and Daniel Reidenbach; what is new is the
switch variable used here.
Lean checks the reduction, its computability and the conclusion, assuming only the
undecidability of the halting problem for two-counter machines, which is Theorem~6 of
Andrej Dudenhefner and goes back to Marvin Minsky.

This work has not yet been reviewed by experts. The proofs, Lean formalization
and text were produced by AI models from OpenAI and Anthropic, working under the
author's direction.
\end{abstract}

\section{Introduction}

Can an algorithm tell whether two patterns generate the same erasing pattern
language? We show that no algorithm can, already over the alphabet $\{0,1\}$.
Hence patterns over two letters have no computable normal form for their erasing
languages, unlike in the nonerasing case. Over two letters, equality stays undecidable
even for patterns with the same blocks of letters in the same order.

Let $\Sigma$ be a finite alphabet, whose elements we call letters, and let $X$
be a countably infinite set of variables disjoint from $\Sigma$. A
\emph{pattern} over $\Sigma$ is a nonempty word over $\Sigma\cup X$. A
\emph{substitution} is a morphism $\sigma\colon(\Sigma\cup X)^*\to\Sigma^*$ with
$\sigma(a)=a$ for every $a\in\Sigma$; it may send variables to the empty word
$\eps$. The \emph{erasing pattern language}, or E-pattern language, of $P$ is
\[
  \Lang(P)=\{\sigma(P):\sigma\text{ is a substitution}\}.
\]
Pattern languages were introduced by Angluin \cite{angluin} with nonempty
substitutions only, and the erasing version by Shinohara \cite{shinohara}. Angluin
proved that in the nonerasing case two patterns over at least two letters
generate the same language exactly when they agree up to renaming variables
\cite{angluin}.

Fil\'e \cite{file} studied equality of erasing languages and gave a method for deciding
their inclusion for patterns without letters, over at least two letters. Jiang, Salomaa,
Salomaa and Yu \cite{jssy} proved this inclusion decidable over every finite alphabet, and
inclusion in general undecidable for both kinds of pattern language. They left equality of erasing languages open and
conjectured it decidable. Ohlebusch and Ukkonen \cite{ou}
proved equality decidable in several cases and conjectured a criterion for it
over alphabets with at least three letters, which Reidenbach \cite{reidenbach} disproved for three and four letters. D\'anyi and F\"ul\"op \cite{df} noted that
the two-letter case remained open and proved a necessary condition for equality over two
letters \cite[Theorem~6]{df}. Their claim that equality is
decidable over three or more letters rested on a lemma that, as they later acknowledged
\cite{dfletter}, Ohlebusch and Ukkonen had refuted. Appendix~\ref{app-similar} concerns
another claim based on it. Freydenberger and Reidenbach refuted the lemma for every
finite alphabet \cite[Theorem~6]{fr} and proved that inclusion of erasing languages is
undecidable over every fixed finite alphabet with at least two letters \cite[Theorem~2]{fr}. Nowotka and Wiedenh\"oft proved
that equality becomes undecidable if the input may restrict each variable
to a regular language \cite{nwregular} or impose linear conditions on the
lengths of the substituted words \cite{nwlength}. They described adapting
such proofs to patterns without constraints as ``a final challenge'' \cite{nwlength} that
would settle the question, which Jansen et al.\ still called open in 2026
\cite{jansen}. Corollary~\ref{cor-main} settles it for two
letters and when the alphabet is part of the input.

\begin{theorem}\label{thm-main}
There is an algorithm that takes a two-counter machine $M$ (Section~\ref{sec-tests}) and a configuration
$c_0$ and returns patterns $P$ and $Q$ over $\{0,1\}$ such that
$\Lang(P)=\Lang(Q)$ if and only if $M$ does not halt from $c_0$. The pattern $Q$
is obtained from $P$ by deleting the three occurrences of one variable.
\end{theorem}

The next theorem goes back to Minsky \cite{minsky}, and we use the form given by
Dudenhefner. A configuration $x$ is \emph{terminating} in $M$ if $M$ halts from $x$.

\begin{cited}[Dudenhefner {\cite[Theorem~6]{dudenhefner}}]\label{thm:halting}
Two-counter machine halting is undecidable: given a two-counter machine $M$ and a
configuration $x$, is $x$ terminating in $M$?
\end{cited}

\begin{corollary}\label{cor-main}
No algorithm decides, given two patterns $P$ and $Q$ over $\{0,1\}$, whether
$\Lang(P)=\Lang(Q)$. Hence no algorithm decides this uniformly for all
finite alphabets with at least two letters. Nor is there a computable normal form:
no computable function takes equal values on two patterns over $\{0,1\}$ exactly
when their erasing pattern languages are equal.
\end{corollary}

For every fixed finite alphabet with three or more letters it stays open whether equality is
decidable.

\section{Computations and tests}\label{sec-tests}

We use the two-counter machines of \cite[Definition~2]{dudenhefner}. A machine
$M$ is a list of instructions numbered $0,\dots,m-1$, and a configuration is a
triple $(q,a,b)$ of natural numbers: the number of the next instruction and the
values of the two counters. An increment instruction adds one to a specified
counter and passes to instruction $q+1$. A decrement instruction with target $j$
passes to $q+1$ if its counter is zero, and otherwise subtracts one from it and
passes to $j$. The machine halts when $q\ge m$, that is, when there is no
instruction $q$.

Let $K=m+4$, and for a natural number $q$ let $\hat q=\min(q,m)+1$. We encode a
configuration $c=(q,a,b)$ by the word
\[
 [c]=0^{\hat q}\,1^{a+1}\,0^{m+2}\,1^{b+1}.
\]
If $M$ halts from $c_0$ through the configurations $c_0,c_1,\dots,c_r$, the
\emph{halting history} is the word
\begin{equation}\label{eq-history}
 D=0^K1\,[c_0]\,[c_1]\cdots[c_r]\,0^{m+3}11 .
\end{equation}
A \emph{border} of a word is a nonempty proper prefix that is also a suffix.

\begin{lemma}\label{lem-border}
If $M$ halts from $c_0$, then $D$ begins with $0$, ends with $11$ and has no border. Its longest run
of zeros has length $K$.
\end{lemma}
\begin{proof}
The runs of zeros after the first have length at most $m+3$, so $0^K$ occurs in $D$ only at the beginning. A
border of length greater than $K$ would begin with a second occurrence of
$0^K$. A border of length at most $K$ would consist of zeros, as a prefix of $D$,
and end in $1$, as a suffix.
\end{proof}

\begin{definition}\label{def-test}
A \emph{test} is a pattern $\pi$ over $\{0,1\}$ whose variables are of two kinds.
A \emph{context variable} occurs once, as the first or last symbol of $\pi$, and
there is at least one. Each other variable is \emph{unary}, and each of its
occurrences directly follows a letter $1$. A word $w$ \emph{satisfies} $\pi$ if
$w=\sigma(\pi)$ for a substitution $\sigma$ with $\sigma(u)\in\{1\}^*$ for every
unary variable $u$.
\end{definition}

In that case $\sigma(u)1=1\sigma(u)$ is a factor of $w$ for every unary $u$.

\begin{lemma}\label{lem-errors}
From $M$ and $c_0$ one can compute tests $\pi_1,\dots,\pi_n$, with $\pi_1=Y0$, such that
the following hold.
\begin{enumerate}
\item[(a)] If $M$ does not halt from $c_0$, then every word that begins with $0$ and ends
with $1$ satisfies at least one of the tests.
\item[(b)] If $M$ halts from $c_0$, then the halting history satisfies none of them.
\end{enumerate}
\end{lemma}

The tests are listed in Appendix~\ref{app-tests}, where the lemma is proved.

\section{The two patterns}\label{sec-patterns}

\paragraph{The idea.}
In the reduction for inclusion of Jiang, Salomaa, Salomaa and Yu, developed
further in \cite{fr,thesis}, the left pattern produces a
word that may encode a computation, and the right pattern can produce the same
word exactly when the encoding contains an error. The errors are described by
finitely many tests, one of which is selected by the substitution. For equality
the right pattern must in turn be contained in the left one. We obtain this for
free by letting $Q$ arise from $P$ by erasing a variable. The price is that
all the tests now occur in $P$ as well, where their variables can take
arbitrary values, and $Q$ must reproduce the result. In \cite{nwregular,nwlength} the
constraints keep these values under control.

Here the control comes from a variable $x$, which serves as a switch. If $\sigma(x)$ is a power of a
single letter, then $Q$ can copy $\sigma$ on every test and absorb the missing
variable elsewhere. If $\sigma(x)$ contains both letters and $M$ does not halt, then $Q$ can erase
$x$, and the word $\sigma(x)$ left over in each row that contains $x$ provides the letters
needed to skip all arbitrary values and to select a single test. On the
particular word used to show $\Lang(P)\not\subseteq\Lang(Q)$, the variable $x$
\emph{must} be erased, by Lemma~\ref{lem-switch}. Saarela \cite{saarela} used a different switch, also
based on an unavoidable property of binary words, to dispose of unwanted
substitutions in proving that inclusion is undecidable for nonerasing languages
of patterns without letters. The hardest point is to force $Q$ to test the whole
encoded word.
Lemma~\ref{lem-copy} does this by comparing prefixes and suffixes of a word that has
no border.

\paragraph{The rows.}
The patterns are concatenations of \emph{rows}, each preceded by a separator. In
the rows below, each $\st$ stands for a new variable that occurs nowhere else in
$P$, except when a row is listed twice. All variables written with different names are
distinct.

\paragraph{The switch.} Three rows of $P$ contain the variable $z$; deleting it gives
the corresponding rows of $Q$. The variables $A,B,z$ occur in no other row.
\begin{align}
 P\colon\quad& \st\,0\,A\,z\,x^4\,1\,\st &  Q\colon\quad& \st\,0\,A\,x^4\,1\,\st \tag{S1}\label{row-S1}\\
        & \st\,0\,x^4\,z\,B\,1\,\st &         & \st\,0\,x^4\,B\,1\,\st \tag{S2}\label{row-S2}\\
        & \st\,A\,z\,B\,\st         &         & \st\,A\,B\,\st         \tag{S3}\label{row-S3}
\end{align}
All other rows are the same in $P$ and $Q$.

\paragraph{The selector.} For $0\le i\le n$ take variables $h_i$ and $j_i$. For $i\ge1$ they will play the
roles of the letters $1$ and $0$ in the test $\pi_i$, and the index $0$ will take care of
words that do not begin with $0$. Write $H=h_0h_1\cdots h_n$ and $J=j_0j_1\cdots j_n$, and take
variables $R$, $T$, $d$ and $F$. The rows are
\begin{gather}
 x\,H\,R^2\,0\,\st \tag{T1}\label{row-T1}\\
 \st\,1\,T^2\,J\,x \tag{T2}\label{row-T2}\\
 \st\,x\,H\,J\,\st \tag{T3}\label{row-T3}\\
 \st\,x\,(h_0j_0)(h_1j_1)\cdots(h_nj_n)\,\st \tag{T4}\label{row-T4}\\
 \st\,x\,(h_nj_n)\cdots(h_1j_1)(h_0j_0)\,\st \tag{T5}\label{row-T5}\\
 \st\,1\,x\,d^4\,0\,\st \tag{C0}\label{row-C0}\\
 d\,x\,h_0\,F\,0\,\st \tag{F}\label{row-F}
\end{gather}

\paragraph{The tests.} For a word $e$ in variables, the \emph{group} of $e$ consists of the five rows
\begin{gather}
 d\,x\,e\,U_e\,1\,\st \tag{C1}\label{row-C1}\\
 d\,x\,e\,V_e\,0\,\st \tag{C2}\label{row-C2}\\
 \st\,1\,W_e\,e\,x\,d \tag{C3}\label{row-C3}\\
 \st\,0\,Y_e\,e\,x\,d \tag{C4}\label{row-C4}\\
 x\,U_e\,1\,\st \tag{C5}\label{row-C5}
\end{gather}
with new variables $U_e,V_e,W_e,Y_e$. For the substitutions $\sigma$ and $\theta$ of
Section~\ref{sec-halts} it will force $\theta(e)=\sigma(d)$.
For $1\le i\le n$ let $\hat\pi_i$ be obtained from $\pi_i$ by replacing the letter $1$
by $h_i$ and the letter $0$ by $j_i$, and by renaming its variables so that no two
tests share any. For each unary variable $u$ of $\hat\pi_i$ take new variables
$G_u,N_u$. The rows for the test $\pi_i$ are the group of $\hat\pi_i$ and, for each
occurrence of a unary variable $u$ in $\hat\pi_i$, the groups of
\[
 G_u\,u\,h_i\,N_u\qquad\text{and}\qquad G_u\,h_i\,u\,N_u .
\]
If $u$ occurs twice, the rows of these two groups are listed twice, with the same
variables. Let $\Expr$ be the set of all the words $e$ whose groups have been used.

\paragraph{The separator.} Let $s$ be the total length of all rows of $P$, and let
$\lambda=Ks+1$. Then $P$ is the concatenation of
its rows in the order given, with the word $10^\lambda1$ in front of each row, and $Q$ is
obtained from $P$ by deleting $z$.

Both patterns are computable from $M$ and $c_0$. Every substitution of $Q$ extends
to $P$ by $z\mapsto\eps$, so $\Lang(Q)\subseteq\Lang(P)$ always holds.
Theorem~\ref{thm-main} therefore follows from Propositions~\ref{prop-cover}
and~\ref{prop-separate}.

\section{If the machine does not halt}

\begin{proposition}\label{prop-cover}
If $M$ does not halt from $c_0$, then $\Lang(P)\subseteq\Lang(Q)$. More precisely, for
every substitution $\sigma$ there is a substitution $\theta$ with $\theta(Q)=\sigma(P)$ such that
$\theta$ agrees with $\sigma$ except on $z$, $A$, $B$ and the variables $\st$ of the switch
if $\sigma(x)$ is a power of one letter, and $\theta(x)=\eps$ if $\sigma(x)$ contains both letters.
\end{proposition}
\begin{proof}
Let $\sigma$ be a substitution. We find a substitution $\theta$ that maps each
row of $Q$ to the image under $\sigma$ of the corresponding row of $P$; then
$\theta(Q)=\sigma(P)$. The variables $\st$ at the ends of rows absorb whatever is left over, so
where a row begins or ends with $\st$ we only need a suffix, prefix or factor of the
required word.

\emph{Case 1: $\sigma(x)$ is a power of one letter.} Let $\theta$ agree with
$\sigma$ except on $z$, $A$, $B$ and the variables $\st$ of the switch. All common
rows then agree. If $\sigma(x)=1^k$ with $k\ge1$, put $\theta(A)=\eps$ and
$\theta(B)=\sigma(zB)$. Rows \eqref{row-S2} and \eqref{row-S3} are clear. For
\eqref{row-S1} we need a factor $01^{4k+1}$ of $0\,\sigma(Az)1^{4k}1$, and it is found at
the last $0$ of this word. If $\sigma(x)=0^k$ with $k\ge0$, put
$\theta(A)=\sigma(Az)$ and $\theta(B)=\eps$. Rows \eqref{row-S1} and \eqref{row-S3} are
clear, and for \eqref{row-S2} we need a factor $0^{4k+1}1$ of
$0^{4k+1}\sigma(zB)1$, which is found at the first $1$ of this word.

\emph{Case 2: $\sigma(x)$ contains both letters.} Write $w=\sigma(x)$ and
$\delta=\sigma(d)$, and put
\[
 \theta(x)=\theta(d)=\theta(A)=\theta(B)=\eps .
\]
In \eqref{row-S1} and \eqref{row-S2} we need the factor $01$, which occurs because the image
under $\sigma$ contains the displayed $0$ and, further right, the displayed
$1$. In the same way the factor $10$ needed in \eqref{row-C0} occurs. Row \eqref{row-S3}
is trivial.

\emph{The selector.} Let $w$ begin with exactly $a$ ones and end with exactly
$b$ zeros. Put $\theta(R)=1^{\lfloor a/2\rfloor}$ and
$\theta(T)=0^{\lfloor b/2\rfloor}$. We choose one index $i$, put $\theta(h_i)=1$
if $a$ is odd and $\theta(j_i)=0$ if $b$ is odd, and let $\theta$ erase all other
$h_k,j_k$. Then $\theta(H)\theta(R)^2=1^a$ and $\theta(T)^2\theta(J)=0^b$, so
\eqref{row-T1} and \eqref{row-T2} hold: $1^a0$ is a prefix of $w$ and $10^b$ a suffix. Rows \eqref{row-T3}--\eqref{row-T5}
all need the factor $\theta(H)\theta(J)$ of $w$. This is clear if it has length
at most one. Otherwise it is $10$, and $w$ begins with $1$ and ends with $0$, so
$10$ occurs in $w$.

\emph{The tests.} Suppose that
\begin{equation}\label{eq-copies}
 \theta(e)=\delta\qquad\text{for every }e\in\Expr .
\end{equation}
Then rows \eqref{row-C1}--\eqref{row-C5} can be matched. Indeed, write
$w=0^p1\cdots$, where $p\ge0$, and put $\theta(U_e)=0^p$. Then
$\delta0^p1$ is a prefix of $\delta w$, as \eqref{row-C1} requires, and $0^p1$ is a
prefix of $w$, as \eqref{row-C5} requires. In \eqref{row-C2} take for $\theta(V_e)$ the
ones before the first $0$ of $w$. In \eqref{row-C3} and \eqref{row-C4} take for
$\theta(W_e)$ and $\theta(Y_e)$ the letters of $w$ after its last $1$ and after its last
$0$, respectively. Row \eqref{row-F} requires that
\begin{equation}\label{eq-first}
 \theta(h_0)\theta(F)0\text{ is a prefix of }\delta w
\end{equation}
for a suitable $\theta(F)$. If $\theta(h_0)=\eps$, this holds because $w$
contains a $0$. In particular, it holds if $i\ne0$ or $a$ is even.

It remains to choose $i$ and the values of the variables in the expressions so
that \eqref{eq-copies} and \eqref{eq-first} hold. For $k\ge1$ with $k\ne i$, the letters of
$\pi_k$ are erased. We erase its unary variables too, give one
context variable of $\hat\pi_k$ the value $\delta$ and erase the other, if there is one,
and put $\theta(G_u)=\delta$, $\theta(N_u)=\eps$. This gives \eqref{eq-copies} for the expressions of
$\pi_k$. The index $i$ is chosen as follows.
\begin{itemize}
\item If $a$ is even, choose $i=0$.
\item If $a$ is odd and $b$ is even, choose $i=1$. The only expression of
$\pi_1$ is $\hat\pi_1=Yj_1$, and $\theta(j_1)=\eps$, so $\theta(Y)=\delta$ works.
\item If $a$ and $b$ are odd and $\delta$ is empty or begins with $1$, choose
$i=0$. The word $\delta w$ begins with $1$, since $w$ does, and contains a later
$0$, so \eqref{eq-first} holds with $\theta(h_0)=1$.
\item If $a$ and $b$ are odd and $\delta$ begins with $0$, choose $i\ge1$ such that
$\delta$ satisfies $\pi_i$. If $\delta$ ends with $0$, we can take $i=1$, and
otherwise $i$ exists by Lemma~\ref{lem-errors}(a), since $M$ does not halt. As $\theta(h_i)=1$ and
$\theta(j_i)=0$, we can give the variables of $\hat\pi_i$ values with
$\theta(\hat\pi_i)=\delta$ for which each unary $u$ has a value in $\{1\}^*$. Then
$\theta(u)1=1\theta(u)$ is a factor of $\delta$, and suitable values of
$G_u$ and $N_u$ give
$\theta(G_u\,u\,h_i\,N_u)=\theta(G_u\,h_i\,u\,N_u)=\delta$.\qedhere
\end{itemize}
\end{proof}

\section{If the machine halts}\label{sec-halts}

\begin{proposition}\label{prop-separate}
If $M$ halts from $c_0$, then $\Lang(P)\not\subseteq\Lang(Q)$.
\end{proposition}

Define a substitution $\sigma$ by
\[
 \sigma(x)=10,\qquad \sigma(z)=01,\qquad \sigma(d)=D,
\]
and $\sigma(v)=\eps$ otherwise. Suppose $\theta(Q)=\sigma(P)$ for a substitution $\theta$.

\begin{lemma}\label{lem-align}
If $M$ halts from $c_0$ and $\theta(Q)=\sigma(P)$, then $\theta$ maps each row of $Q$
to the image under $\sigma$ of the corresponding row of $P$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem-border}, the image under $\sigma$ of a single letter or variable contains
at most $K$ consecutive zeros. So a run of zeros in the image of a row has length at
most $Ks<\lambda$. The letters $1$ at the ends of the separators keep runs in different
rows apart. Hence the word $10^\lambda1$ occurs in
$\sigma(P)$ only at the separators. The word $\theta(Q)$ contains as many separators,
in order, and therefore they occupy the same positions.
\end{proof}

\begin{lemma}\label{lem-switch}
If $M$ halts from $c_0$ and $\theta(Q)=\sigma(P)$, then $\theta(x)=\eps$.
\end{lemma}
\begin{proof}
Write $\xi=\theta(x)$, $\alpha=\theta(A)$ and $\beta=\theta(B)$. By
Lemma~\ref{lem-align}, $0\alpha\xi^41$ is a factor of $001(10)^41$,
$0\xi^4\beta1$ is a factor of $0(10)^4011$, and $\alpha\beta$ is a factor of
$01$. The first word has length $12$, so $|\xi|\le2$. It has no four consecutive
equal letters, so $\xi$ is $\eps$, $01$ or $10$. In the second word $(01)^4$
occurs only at the beginning, where no $0$ precedes it, so $\xi\ne01$.
Suppose that $\xi=10$. In each of the two words $(10)^4$ occurs only at the
displayed place. In the first it follows $001$, so $\alpha\in\{1,01\}$. In the
second it is followed by $011$, so $\beta\in\{0,01\}$. Then $\alpha\beta$ contains $10$ and is
not a factor of $01$.
\end{proof}

\begin{lemma}\label{lem-select}
If $M$ halts from $c_0$ and $\theta(Q)=\sigma(P)$, then there is an index $i$
with $\theta(h_i)=1$ and $\theta(j_i)=0$, and $\theta$ erases all other $h_k$ and $j_k$.
\end{lemma}
\begin{proof}
By \eqref{row-T1}, $\theta(H)\theta(R)^20$ is a prefix of $100$. If $\theta(H)$ were
empty, then $\theta(R)^20$ would be a prefix of $100$, which is impossible for
$\theta(R)$ empty and for $|\theta(R)|=1$. Similarly, by \eqref{row-T2},
$1\theta(T)^2\theta(J)$ is a suffix of $110$, and $\theta(J)\ne\eps$. By
\eqref{row-T3}, $\theta(H)\theta(J)$ is a factor of $10$, so $\theta(H)=1$ and
$\theta(J)=0$. Hence $\theta(h_i)=1$ and $\theta(j_k)=0$ for unique
$i$ and $k$, and all other values are empty. If $k<i$, row \eqref{row-T4}
would give the factor $01$ of $10$, and if $k>i$, row \eqref{row-T5} would. So
$k=i$.
\end{proof}

\begin{lemma}\label{lem-copy}
If $M$ halts from $c_0$ and $\theta(Q)=\sigma(P)$, then $\theta(d)=\eps$, and
$\theta(e)=D$ for every $e\in\Expr$.
\end{lemma}
\begin{proof}
Put $\eta=\theta(d)$ and $\omega=\theta(e)$. Since $\theta(x)=\eps$, rows
\eqref{row-C1} and \eqref{row-C2} show that $\eta\omega$, followed by at least one more
letter, is a prefix of both $D101$ and $D100$. So $\eta\omega$ is a prefix of
$D10$. Rows \eqref{row-C3} and \eqref{row-C4} show in the same way that $\omega\eta$ is
a suffix of $10D$. Consequently $\eta$ is a prefix of $D10$ and a suffix of $10D$.

By \eqref{row-C0}, $1\eta^40$ is a factor of $110D^40$. Comparing lengths gives
$|\eta|\le|D|$, so $\eta$ is both a prefix and a suffix of $D$, and
$\eta\in\{\eps,D\}$ by Lemma~\ref{lem-border}. Suppose that $\eta=D$. The factor
$1D^40$ is only two letters shorter than $110D^40$. Its last letter $0$ cannot
be one of the two letters before the final $0$, because $D$ ends with $11$. So
the factor is a suffix, and its first letter is the $0$ of $110$, not a $1$. This
is a contradiction, and $\eta=\eps$.

Now $\omega$ is a prefix of $D10$ and a suffix of $10D$. If
$|\omega|=|D|+2$, then $D10=10D$, but these words begin with different letters. If
$|\omega|=|D|+1$, then $D1=0D$, but these words contain different numbers of
ones. If $0<|\omega|<|D|$, then $\omega$ is a border of $D$. Finally, suppose
that $\omega=\eps$. By \eqref{row-C5}, $\theta(U_e)1$ is a prefix of $101$ and so
begins with $1$. By \eqref{row-C1}, it is a prefix of $D101$ and so begins with $0$, a
contradiction. Hence $\omega=D$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop-separate}]
Let $i$ be the index of Lemma~\ref{lem-select}. If $i=0$, then row \eqref{row-F} shows that
$1\theta(F)0$ is a prefix of $D100$, which begins with $0$. So $i\ge1$, and
$\theta(\hat\pi_i)=D$ by Lemma~\ref{lem-copy}. For each unary variable $u$ of
$\hat\pi_i$ the same lemma gives
\[
 \theta(G_u)\,\theta(u)1\,\theta(N_u)=D=\theta(G_u)\,1\theta(u)\,\theta(N_u),
\]
so $\theta(u)1=1\theta(u)$ and therefore $\theta(u)\in\{1\}^*$. Since
$\theta(h_i)=1$ and $\theta(j_i)=0$, this means that $D$ satisfies $\pi_i$, which
contradicts Lemma~\ref{lem-errors}(b).
\end{proof}

For Corollary~\ref{cor-main}, a decision procedure for equality
over $\{0,1\}$ would decide, through the patterns $P$ and $Q$, whether $M$ halts
from $c_0$. A procedure that takes the alphabet as part of the input would in
particular handle $\{0,1\}$, and comparing the values of a normal form would decide equality.

\section{Formal verification}\label{sec-lean}

The construction, the proofs in Sections~\ref{sec-tests}--\ref{sec-halts} and Appendix~\ref{app-tests}
and Proposition~\ref{prop-similar} are formalized in Lean~4 with Mathlib \cite{archive}. A pattern over $\alpha$ is a list with entries in
$\alpha\oplus\mathbb N$, where the natural numbers are the variables, and
\texttt{language p} is the set of the words obtained from \texttt{p} under all functions
from $\mathbb N$ to words. The file \texttt{Paper.lean} states each numbered result of this
paper. The first part of Corollary~\ref{cor-main} reads as follows, in
\texttt{Main.lean}.
\begin{verbatim}
theorem binary_equivalence_undecidable
    (halting : ¬ ComputablePred fun i : Machine × Config =>
      (StateTransition.eval (step i.1) i.2).Dom) :
    ¬ ∃ f : Pattern (Fin 2) × Pattern (Fin 2) → Bool, Computable f ∧
      ∀ p q, p ≠ [] → q ≠ [] → (f (p, q) = true ↔ language p = language q)
\end{verbatim}
Here \texttt{Computable} is Mathlib's notion for functions on encodable data. In the second
part the input also contains the number $k\ge2$ of letters, and in the third the normal form
may take values in any type of encodable data.

The hypothesis \texttt{halting} is Theorem~\ref{thm:halting}, which our formalization assumes and
does not prove. Its machines, steps and arbitrary initial configurations are those of
Section~\ref{sec-tests}, and \texttt{eval} is Mathlib's notion of running a step function until
it stops. Theorem~\ref{thm-main} does not need this hypothesis. In Lean it says that $P$ and $Q$
are primitive recursive functions of $M$ and the configuration.

\begin{appendices}
\section{The error tests}\label{app-tests}

We list the tests of Lemma~\ref{lem-errors} and prove the lemma. Throughout, $Y$ and
$Y'$ are context variables, and $r,s,t,u,u'$ are unary variables. Let
$S=0^K1[c_0]0$. The first test is $Y0$, and the others are
\begin{enumerate}
\item[(i)] $v\bar eY'$ for every prefix $ve$ of $S$, where $e$ is a letter and $\bar e$ is the other letter;
\item[(ii)] $Yv$ for every nonempty prefix $v$ of $S$;
\item[(iii)] $Y10^k1u$ for $1\le k\le m+2$;
\item[(iv)] for each $q<m$, the tests for the transitions from $q$ that are described next.
\end{enumerate}

An increment instruction allows one transition, and a decrement instruction allows two, one
if the tested counter is zero and one if it is positive. A transition determines the next
instruction number $p$ and, for each counter, one of the lines of Table~\ref{eq-updates}. The counter that is not
affected by the instruction belongs to the second line. Let $\alpha$ and $\beta$ be the entries
in the column ``old'' for the first and the second counter, with $u'$ in place of $u$ in $\beta$. The tests for this transition are
\begin{equation}\label{eq-wrong}
 Y\,1\,0^{q+1}\,\alpha\,0^{m+2}\,\beta\,\gamma\,Y'
\end{equation}
where $\gamma$ is one of
\[
 0^k1\ (1\le k<\hat p),\qquad 0^{\hat p+1},\qquad
 0^{\hat p}1t0^k1\ (1\le k\le m+1),\qquad 0^{\hat p}1t0^{m+3},
\]
and moreover the tests
\begin{equation}\label{eq-wrongrun}
 Y\,1\,0^{q+1}\,\alpha'\,0^{m+2}\,\beta\,0^{\hat p}\,\gamma'\,Y'
 \qquad\text{and}\qquad
 Y\,1\,0^{q+1}\,\alpha\,0^{m+2}\,\beta'\,0^{\hat p}1t0^{m+2}\,\gamma''\,Y'
\end{equation}
for all pairs $(\alpha',\gamma')$ in the line of the first counter and all pairs
$(\beta',\gamma'')$ in the line of the second.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
change of the counter & old & pairs\\\hline
zero, unchanged & $1$ & $(1,\,11)$\\
unchanged & $1u$ & $(1r1s,\,1r0),\ (1r,\,1r1)$\\
increased by one & $1u$ & $(1r,\,1r0),\ (1r1s,\,1r0),\ (1r,\,1r11)$\\
positive, decreased by one & $11u$ & $(1r11s,\,1r0),\ (11r,\,1r1)$
\end{tabular}
\caption{The old run of ones, and the pairs of an old run and the beginning of a wrong new run.}\label{eq-updates}
\end{table}

A counter with value $a$ is encoded by a run of $a+1$ ones. In each line of the table, the
pairs describe the wrong new runs: if an old run of length $k$ satisfies the condition of the line, then a new
run of length $l\ge1$, followed by a $0$, is given by one of the pairs if and only if $l$ is not the correct length. The pairs
whose second entry ends in $0$ cover the runs that are too short, and the others those
that are too long. For instance, in the last line $k\ge2$, the first pair covers $l\le k-2$ and the second $l\ge k$.

\begin{proof}[Proof of Lemma~\ref{lem-errors}]
All the patterns listed are tests in the sense of Definition~\ref{def-test}, and the
list is finite and computable.

(a) Let $W$ be a word that begins with $0$, ends with $1$ and satisfies none of the tests. We
show that $M$ halts from $c_0$. By (ii), $W$ is not a prefix of $S$, and by
(i) it does not deviate from $S$ at any letter. So $S$ is a prefix of $W$.

We claim that $M$ halts from $c$ whenever $W=U1[c]Z$ for some word $U$, a configuration
$c=(q,a,b)$ and a word $Z$ that begins with $0$. For $c=c_0$ this gives the result. We use induction on the length of $Z$. If
$q\ge m$, then $M$ halts at $c$. Otherwise let $c'=(p,a',b')$ be the successor of $c$, and consider the tests for the
transition from $c$ to $c'$. In these the entries $\alpha$ and $\beta$ can be matched with the
runs $1^{a+1}$ and $1^{b+1}$ of $[c]$. Since $W$ ends with $1$, each
run of zeros in $Z$ is followed by a $1$. By the first two choices of $\gamma$ in \eqref{eq-wrong}, $Z$ begins with exactly $\hat p$ zeros. By
(iii), $W$ does not end with the following run of ones, and by the first tests in
\eqref{eq-wrongrun} this run has length $a'+1$. By the last two choices of $\gamma$, the next run of zeros has
length $m+2$. By (iii) again, $W$ does not end with the run of ones after it, and by the second tests in
\eqref{eq-wrongrun} this run has length $b'+1$. Thus $W=U'1[c']Z'$ where $Z'$ begins with $0$ and is shorter than
$Z$, and $M$ halts from $c'$ by induction. Hence it halts from $c$.

(b) The history $D$ ends with $1$, so it does not satisfy $Y0$. It begins with $S$,
since the code $[c_0]$ is followed by a $0$, so it satisfies no test in (i). It satisfies none in (ii), because $D$ has no border and $S$ is a proper prefix of it. Its
last run of zeros has length $m+3$, so it satisfies none in (iii).

Suppose that $D$ satisfies a test in (iv). Then $D$ has a factor $10^{q+1}1^k0^{m+2}1^l0$ with $q<m$ and
$k,l\ge1$, where the last letter $0$ is the first letter of what follows $\beta$ or $\beta'$. Such a factor occurs in $D$ only at the
code of a configuration $c=(q,k-1,l-1)$ of the computation. Since $q<m$, the code of the successor $c'$ comes next, and
then another $0$. The runs $1^k$ and $1^l$ match the entries for the old runs, so the
transition considered in the test is the one from $c$ to $c'$. But each choice of $\gamma$ in \eqref{eq-wrong} differs from the
beginning of $[c']0$, and so do the continuations in \eqref{eq-wrongrun}, by the property of the
table. This is a contradiction.
\end{proof}

\section{Similar patterns}\label{app-similar}

D\'anyi and F\"ul\"op \cite{df} call two patterns \emph{similar} if they have the same
blocks of letters in the same order, with variables between consecutive blocks. They state that
inclusion, and hence equality, is decidable for similar patterns over two or more letters
\cite[Theorem~2]{df}. Ohlebusch and Ukkonen listed
inclusion for similar patterns as an open question \cite{ou}.
By (c) below, equality is undecidable for similar patterns over $\{0,1\}$.

\begin{proposition}\label{prop-similar}
\begin{enumerate}
\item[(a)] The patterns $P$ and $Q$ are similar.
\item[(b)] No morphism that fixes the letters and maps variables to words of variables takes $Q$ to $P$.
\item[(c)] No algorithm decides, given two similar patterns over $\{0,1\}$, whether their erasing
pattern languages are equal.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) In \eqref{row-S1}--\eqref{row-S3} the variable $z$ always stands next to another variable.

(b) Such a morphism $h$ would map each block of variables of $Q$ to the corresponding block of $P$.
We count $z$. By \eqref{row-S1} it occurs once in $h(A)$ and not in $h(x)$, and by \eqref{row-S2} once in
$h(B)$. But by \eqref{row-S3} it occurs at most once in $h(A)h(B)$.

(c) This follows from (a) and Theorems~\ref{thm-main} and~\ref{thm:halting}.
\end{proof}

The proof of \cite[Theorem~2]{df} uses Lemma~1 there to obtain, from an inclusion
$\Lang(\alpha)\subseteq\Lang(\beta)$ between similar patterns, a morphism as in (b) that takes
$\beta$ to $\alpha$. Ohlebusch and Ukkonen refuted that lemma \cite{ou}, and Freydenberger and
Reidenbach refuted it for every finite alphabet \cite[Theorem~6]{fr}. If $M$ does not halt from $c_0$, then $P$ and $Q$ are a further
counterexample, by Propositions~\ref{prop-cover} and~\ref{prop-similar}.
\end{appendices}


\begin{thebibliography}{99}
\bibitem{angluin}
D. Angluin, Finding patterns common to a set of strings, \emph{J. Comput. System
Sci.} \textbf{21} (1980), no.~1, 46--62.
\href{https://doi.org/10.1016/0022-0000(80)90041-0}{doi:10.1016/0022-0000(80)90041-0}.

\bibitem{archive}
P. Graham, Lean formalization accompanying this paper, 2026,
\href{https://github.com/6/clank-lab/tree/erasing-pattern-equivalence-v1/results/erasing-pattern-equivalence}{version~1}.

\bibitem{df}
G. D\'anyi and Z. F\"ul\"op, A note on the equivalence problem of E-patterns,
\emph{Inform. Process. Lett.} \textbf{57} (1996), no.~3, 125--128.
\href{https://doi.org/10.1016/0020-0190(95)00212-X}{doi:10.1016/0020-0190(95)00212-X}.

\bibitem{dfletter}
G. D\'anyi and Z. F\"ul\"op, Letter to the editor,
\emph{Inform. Process. Lett.} \textbf{58} (1996), no.~6, 327.
\href{https://doi.org/10.1016/S0020-0190(96)90000-9}{doi:10.1016/S0020-0190(96)90000-9}.

\bibitem{dudenhefner}
A. Dudenhefner, Certified decision procedures for two-counter machines, in:
\emph{7th International Conference on Formal Structures for Computation and
Deduction (FSCD 2022)}, LIPIcs \textbf{228}, 2022, 16:1--16:18.
\href{https://doi.org/10.4230/LIPIcs.FSCD.2022.16}{doi:10.4230/LIPIcs.FSCD.2022.16}.

\bibitem{file}
G. Fil\'e, The relation of two patterns with comparable languages,
\emph{RAIRO Inform. Th\'eor. Appl.} \textbf{23} (1989), no.~1, 45--57.
\href{https://doi.org/10.1051/ita/1989230100451}{doi:10.1051/ita/1989230100451}.

\bibitem{fr}
D. D. Freydenberger and D. Reidenbach, Bad news on decision problems for
patterns, \emph{Inform. and Comput.} \textbf{208} (2010), no.~1, 83--96.
\href{https://doi.org/10.1016/j.ic.2009.04.002}{doi:10.1016/j.ic.2009.04.002}.

\bibitem{thesis}
D. D. Freydenberger, \emph{Inclusion of Pattern Languages and Related Problems},
dissertation, Goethe-Universit\"at Frankfurt am Main, 2011.
\url{https://d-nb.info/1044274719/34}.

\bibitem{jansen}
K. Jansen, D. Nowotka, L. Pirotton, C. Wambsganz and M. Wiedenh\"oft, An analysis of
decision problems for relational pattern languages under various constraints,
\emph{Electron. Proc. Theor. Comput. Sci.} \textbf{451} (2026), 186--200.
\href{https://doi.org/10.4204/EPTCS.451.13}{doi:10.4204/EPTCS.451.13}. First version
\href{https://arxiv.org/abs/2512.07476v1}{arXiv:2512.07476v1}, December 8, 2025.

\bibitem{jssy}
T. Jiang, A. Salomaa, K. Salomaa and S. Yu, Decision problems for patterns,
\emph{J. Comput. System Sci.} \textbf{50} (1995), no.~1, 53--63.
\href{https://doi.org/10.1006/jcss.1995.1006}{doi:10.1006/jcss.1995.1006}.

\bibitem{minsky}
M. L. Minsky, \emph{Computation: Finite and Infinite Machines}, Prentice-Hall,
1967.

\bibitem{nwlength}
D. Nowotka and M. Wiedenh\"oft, The equivalence problem of E-pattern languages
with length constraints is undecidable, in: \emph{36th Annual Symposium on
Combinatorial Pattern Matching (CPM 2025)}, LIPIcs \textbf{331}, 2025,
4:1--4:23.
\href{https://doi.org/10.4230/LIPIcs.CPM.2025.4}{doi:10.4230/LIPIcs.CPM.2025.4}.

\bibitem{nwregular}
D. Nowotka and M. Wiedenh\"oft, The equivalence problem of E-pattern languages
with regular constraints is undecidable, \emph{Theoret. Comput. Sci.}
\textbf{1083} (2026), 116126.
\href{https://doi.org/10.1016/j.tcs.2026.116126}{doi:10.1016/j.tcs.2026.116126}.

\bibitem{ou}
E. Ohlebusch and E. Ukkonen, On the equivalence problem for E-pattern languages,
\emph{Theoret. Comput. Sci.} \textbf{186} (1997), no.~1--2, 231--248.
\href{https://doi.org/10.1016/S0304-3975(96)00289-7}{doi:10.1016/S0304-3975(96)00289-7}.

\bibitem{reidenbach}
D. Reidenbach, An examination of Ohlebusch and Ukkonen's conjecture on the
equivalence problem for E-pattern languages, \emph{J. Autom. Lang. Comb.}
\textbf{12} (2007), no.~3, 407--426.
\href{https://doi.org/10.25596/jalc-2007-407}{doi:10.25596/jalc-2007-407}.

\bibitem{saarela}
A. Saarela, Hardness results for constant-free pattern languages and word
equations, in: \emph{47th International Colloquium on Automata, Languages, and
Programming (ICALP 2020)}, LIPIcs \textbf{168}, 2020, 140:1--140:15.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2020.140}{doi:10.4230/LIPIcs.ICALP.2020.140}.

\bibitem{shinohara}
T. Shinohara, Polynomial time inference of extended regular pattern languages,
in: \emph{RIMS Symposia on Software Science and Engineering}, Lecture Notes in
Comput. Sci. \textbf{147}, Springer, 1983, 115--127.
\href{https://doi.org/10.1007/3-540-11980-9_19}{doi:10.1007/3-540-11980-9\_19}.
\end{thebibliography}
\end{document}